\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,microtype}
\usepackage[top=26mm,bottom=26mm,left=27mm,right=27mm,headheight=14pt]{geometry}
\usepackage{array,booktabs,longtable,ragged2e}
\usepackage{xcolor,fancyhdr,titlesec,needspace}
\definecolor{ink}{HTML}{163044}
\definecolor{accent}{HTML}{00625F}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,
 pdftitle={Relative Quantities in Probability and Information Theory},
 pdfsubject={Reference distributions, Bayesian updating, and the recovery of statistical structure},
 pdfkeywords={likelihood ratio, compositional data, information projection, forecast consistency, relative entropy, Abel coordinate, Lie bracket},
 pdfauthor={Etsuo Kato},pdfdisplaydoctitle=true,bookmarksopen=false]{hyperref}
\titleformat{\section}{\large\bfseries\color{ink}}{}{0pt}{}
\titleformat{\subsection}{\normalsize\bfseries\color{accent}}{}{0pt}{}
\titlespacing*{\section}{0pt}{15pt plus 3pt minus 2pt}{6pt}
\titlespacing*{\subsection}{0pt}{11pt plus 2pt minus 1pt}{4pt}
\renewcommand{\arraystretch}{1.17}
\newcolumntype{P}[1]{>{\RaggedRight\hyphenpenalty=10000\arraybackslash}p{#1}}
\begin{document}
\setlength{\abovedisplayshortskip}{6pt plus 2pt minus 2pt}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Relative Quantities in Probability\\[3pt]and Information Theory\par}
\smallskip
{\normalsize\itshape Reference distributions, Bayesian updating, and the recovery of statistical structure\par}
\medskip
{\large Etsuo Kato\par}
{\small\href{https://orcid.org/0009-0009-4172-0817}{ORCID 0009-0009-4172-0817}\quad\textperiodcentered\quad 4 January 2027\par}
\end{center}
{\color{accent}\hrule height .7pt}
\medskip
\begingroup\small
\textbf{\color{ink}Abstract.}\enspace A comparison of probability laws can be an operation that carries a reference law to a target, a function of an outcome, or a number obtained by averaging. We examine which of these objects survives a common change of evidence and which can be reconstructed from observations. On the open simplex, a normalized ratio is an invertible displacement. Its centered logarithm is additive, while its relative entropy depends on the starting law. We use this distinction to compare characterization of information costs by constrained choice, identification of forecast families by finite tests, and calibration of Abel coordinates by phase distributions. A final example shows how a family of scalar entropy measurements can recover relations among Lie brackets even though one scalar value loses the direction of a displacement. For Abel coordinates we compare how two regularity assumptions affect the accuracy of a Hessian metric. The paper is a selective survey with elementary derivations and worked examples.


\endgroup

\section{1. What is the reference doing?}

If a probability rises from $0.01$ to $0.02$, the increase is one percentage point and the multiplier is two. A rise from $0.50$ to $0.51$ has the same increase. A rise from $0.20$ to $0.40$ has the same multiplier. The choice of a comparison decides which changes count as equal.

The arithmetic question in \cite{Overview} and \cite{Arithmetic} is whether a table of comparisons contains enough information to recover the operations that produced it. Probability adds a constraint. A list of positive numbers must sum to one before it can serve as a probability vector. Normalization destroys a scalar while leaving the ratios of entries intact. This loss can be immaterial for prediction and decisive for evidence.

Let $P,Q$ be strictly positive probability vectors on a finite set $\Omega$ of size $n\ge2$. We use natural logarithms. In the phrase “$P$ relative to $Q$”, $Q$ supplies the denominator. There are at least four experiments.

\begingroup\small\setlength{\LTpre}{4pt}\setlength{\LTpost}{4pt}
\begin{longtable}{@{}P{\dimexpr 0.45\linewidth-3.6pt\relax}P{\dimexpr 0.55\linewidth-4.4pt\relax}@{}}
\toprule
\textbf{\color{ink}Report} & \textbf{\color{ink}With $Q$ given, what can one recover?}\\ \midrule\endhead
$P_i/Q_i$ at every site & $P$ by multiplication\\[2pt]
The same vector up to a common positive factor & $P$ by multiplication and normalization\\[2pt]
$\log(P_i/Q_i)$ at one sampled site & The ratio by exponentiation. The label identifies the site and hence its mass\\[2pt]
$D(P\Vert Q)$ & A level set of possible targets\\[2pt]
\bottomrule\end{longtable}\endgroup

Knowing a report as a function of an experimental control can be far stronger than knowing one of its values. Sections~7–8 vary a prior. Sections~9–10 vary the tests applied to a forecast. Section~11 varies a transformation while holding the input laws fixed.

This selective survey follows the author's Hexagon preprints. We treat their main theorems as cited results, without assuming independent peer review. Sections~7–8 revisit the six three-action papers discussed in \cite{Choice} and add the multiple-statistic criterion \cite{Anchors}, recovery from growing designs \cite{Growing} and sampling thresholds \cite{Sampling}. The organizing question here is what survives a change of reference. We follow it from pairs of distributions in Section~4 through scalar reports in Section~6 to density probes in Section~11.2. Section~12 asks when updating survives aggregation. Appendix~B asks when several scalar reports recover a law. We give elementary derivations without claiming priority for them. Section~8.2 gives a fixed-anchor counterexample to illustrate the quantifiers in \cite{Tail}. Section~11.1 summarizes sharp estimates from the companion preprint \cite{Uniform}.

\section{2. Differences, ratios and odds}

For $p,q\in(0,1)$ the comparisons $p-q$, $p/q$ and
\[
\operatorname{OR}(p,q)=\frac{p/(1-p)}{q/(1-q)}
\]
answer distinct questions. Under exchange of event and complement the difference changes sign, the odds ratio is inverted, and the risk ratio becomes $(1-p)/(1-q)$. In particular a multiplier of two for the event probability has no fixed interpretation for the probability of its complement.

On a two-point space let the evidence have likelihoods $L_1,L_0>0$. The posterior event probability is
\[
B_L(p)=\frac{pL_1}{pL_1+(1-p)L_0}.
\]

Dividing by the posterior complement gives
\[
\operatorname{logit}B_L(p)-\operatorname{logit}p
=\log L_1-\log L_0.
\]

The updated probability depends on $p$. The increment in log odds does not. Two priors receiving the same evidence retain their difference in log odds. For example, a likelihood ratio of three sends $1/4$ to $1/2$ and $1/2$ to $3/4$. Each update adds $\log3$ in log odds. These two updates happen also to have equal probability increments. Starting at $1/10$ gives $1/4$, breaking that coincidence.

Good \cite[pp. 251–252]{Good} asks how to measure evidence and obtains the log likelihood ratio up to scale under an additivity requirement. Here we ask which scale on probabilities makes the effect of any given evidence independent of the prior.

\textbf{Proposition~2.1.} Suppose $F:(0,1)\to\mathbb R$ is continuous and the increment $F(B_L(p))-F(p)$ depends only on $L_1/L_0$ for every positive likelihood. Then $F(p)=a\operatorname{logit}p+b$.

\textbf{Proof.} Write $g(t)=F(e^t/(1+e^t))$. Every real $s$ occurs as a log likelihood ratio, so $g(t+s)-g(t)$ is independent of $t$. Evaluation at zero gives the continuous additive equation for $g-g(0)$. Agreement with a linear function first on the rationals and then on their closure proves the claim. $\square$

This shows what is being assumed when a scale is called natural. A single permitted likelihood ratio would leave a periodic freedom. If $s_0>0$ were the only log increment, ${g(t)=t+\epsilon\sin(2\pi t/s_0)}$ would have the required increment. Even strict increase is compatible with this ambiguity when $2\pi|\epsilon|<s_0$.

\section{3. Relative densities and the change of reference}

Write $R(P,Q)=dP/dQ$ when $P\ll Q$. For equivalent laws on a common measurable space all ratios can be compared outside a common null set for any fixed finite collection. The chain rule gives
\[
R(P,S)=R(P,Q)R(Q,S),\qquad
\ell(P,S)=\ell(P,Q)+\ell(Q,S),
\quad \ell(P,Q)=\log R(P,Q).
\]

Indeed integration of the product over any measurable set gives the probability assigned by $P$. On a finite positive space these identities hold pointwise. For general dominated laws with zeros, a logarithmic difference of two infinities need not be defined. We use equivalence when manipulating logarithms and state weaker assumptions when only an integral is needed.

\subsection{3.1 What normalization removes}

For a measurable function $u$ such that $0<Z_Q(u)=\int e^u\,dQ<\infty$, set
\[
dP_u=e^{u-\psi_Q(u)}dQ,\qquad \psi_Q(u)=\log Z_Q(u).
\]

Two potentials give the same law exactly when they differ by a constant $Q$-almost surely. Further tilting by $v$ gives $P_{u+v}$ whenever the integrals are finite. The normalizers obey
\[
\psi_Q(u+v)=\psi_Q(u)+\psi_{P_u}(v).
\]

Thus the discarded scalar can itself be tracked when marginal likelihoods matter. An experiment reporting only the posterior and prior cannot recover the absolute evidence scale. Multiplying every likelihood by the same positive constant leaves the posterior unchanged.

\subsection{3.2 A sufficient statistic for one comparison}

Let a channel report a finite partition cell $C$ instead of the original outcome. For $Q(C)>0$,
\[
\frac{P(C)}{Q(C)}=\mathbb E_Q[R(P,Q)\mid C].
\]

The reported ratio therefore averages the original ratio under the reference. If the ratio is constant on each cell, the original change of law is recovered by lifting the reported values. Otherwise the cell report cannot generally distinguish two redistributions of $P$ within a cell. Section~6 quantifies the loss using a different average.

\section{4. Subtracting distributions}

Bayes linear spaces \cite{BLS} put the density comparisons of Section~3 into algebraic form. Equivalent measures are considered up to positive scaling, and subtraction is represented by a density ratio. On a finite alphabet the probability representative is unique. Write $\mathcal C(x)=x/\sum_i x_i$ for positive vectors. Using componentwise products and powers, the compositional operations of \cite{Ait} take the form
\[
P\oplus Q=\mathcal C(PQ),\quad
P\ominus Q=\mathcal C(P/Q),\quad
a\odot P=\mathcal C(P^a).
\]

The uniform law $U$ is the identity for $\oplus$. The inverse of $P$ is $\mathcal C(1/P)$. The scalar discarded by an inner normalization disappears at the next normalization. Hence
\[
Q\oplus(P\ominus Q)=P,\qquad
(P\ominus Q)\oplus(Q\ominus S)=P\ominus S.
\]

For $P=(4/5,1/5)$ and $Q=(3/5,2/5)$ the ratio vector is $(4/3,1/2)$ and the normalized answer is $(8/11,3/11)$. Ordinary addition of this answer to $Q$ would not recover $P$. Perturbing $Q$ by it gives unnormalized weights $(24/55,6/55)$ and the required $P$.

\subsection{4.1 Complete invariants for a common update}

Define
\[
\operatorname{clr}(P)_i=\log P_i-\frac1n\sum_j\log P_j.
\]

This is a bijection onto $V=\{x:\sum_i x_i=0\}$, with inverse $x\mapsto\mathcal C(e^x)$. It converts perturbation to addition and powering to scalar multiplication. A common positive likelihood acts by the same translation on both coordinates.

\textbf{Proposition~4.1.} On the positive finite simplex two ordered pairs $(P,Q)$ and $(P',Q')$ have the same normalized difference exactly when some common positive likelihood updates the first pair to the second. Consequently every invariant of ordered pairs under all such updates is a function of $P\ominus Q$.

\textbf{Proof.} A common likelihood cancels upon division up to a scalar. Conversely take $L_i=Q'_i/Q_i$. The second component updates to $Q'$. Equality of normalized ratios gives $P'_i/Q'_i=cP_i/Q_i$ for a constant $c>0$, so the first component updates to $P'$. For the factorization, the pair $(P\ominus Q,U)$ represents the orbit of $(P,Q)$. $\square$

This is a classification of reports with arbitrary codomain in a specified experiment. If only some likelihoods are allowed, the orbits may be smaller. If supports change, translations on $V$ no longer describe every update.

\subsection{4.2 Restricted evidence leaves extra information}

Let $W$ be a vector subspace of $V$ and allow all likelihoods with centered log in $W$. A complete invariant is now
\[
\big(\operatorname{clr}P-\operatorname{clr}Q,\;
\operatorname{clr}Q+W\big).
\]

Equality of the second entries supplies an allowed translation between the references. The first entries ensure this translation carries the targets along. For a statistic $s$ and likelihoods proportional to $e^{\theta s}$, $W$ is spanned by the centered statistic. On a three-point space with distinct sites there is one independent reference coordinate left over after quotienting by this line. This is the coordinate along which the mean-constrained choice experiment can vary.

A related quotient describes how an ambiguity set can change as evidence arrives. Yanç \cite[Theorem~3.7]{Yan} considers compact-valued rules that are continuous in the Hausdorff metric and commute with Bayesian updating across dates. When zero lies in the closure of the admissible centered log likelihood increments, the shape of the set in centered log coordinates can depend only on the likelihood quotient. Here the coset records what remains of a single reference, and the displacement identifies the target relative to it.

Two different uses of averaging already appear. Centering the logarithm gives equal weight to every site and fixes a representative modulo constants. Taking its expectation under a probability law answers a statistical question. An unweighted center on a finite alphabet does not automatically extend to an infinite reference space. Bayes Hilbert spaces \cite{BHS} use a specified reference measure and square-integrability conditions on logarithms. In the finite case the affine description of exponential families in \cite[Theorems~9–10]{BLS} explains the coset above. To classify a pair we also need its displacement.

\section{5. Bayesian updating and choice of origin}

In Bayes linear spaces, updating adds the class of the likelihood to the class of the prior \cite[Theorem~12]{BLS}. Given prior $Q$ and an event $E$ with likelihood $L_i=\Pr(E\mid i)>0$, the posterior $P$ satisfies
\[
\ell(P,Q)_i=\log L_i-\log\Pr(E).
\]

The log posterior-to-prior ratio measures the evidence for an individual state relative to the predictive probability of the event. Taking a difference between states removes the predictive term. Under two observations the second likelihood must be conditional on the first unless conditional independence has been imposed. The normalizer identity in Section~3 accounts for the two predictive terms exactly. Egozcue and Pawlowsky-Glahn \cite{EP} represent the likelihood as a composition and measure its size by the Aitchison norm. The next example compares such a prior-independent displacement with the cost measured by KL.

\subsection{5.1 What stays fixed and what moves}

Take $P=(1/2,1/2)$ and $Q=(1/4,3/4)$. Under likelihood $(3,1)$ the pair becomes $(3/4,1/4)$ and $(1/2,1/2)$. The normalized ratio remains $(3/4,1/4)$. In contrast,
\[
D(P\Vert Q)=\tfrac12\log(4/3),\qquad
D(P'\Vert Q')=\tfrac34\log(3/2)+\tfrac14\log(1/2).
\]

The values are about $0.14384$ and $0.13081$ nats. Applying the inverse likelihood $(1,3)$ to the updated pair restores the original pair, increasing KL from $0.13081$ to $0.14384$. This increase is consistent with data processing. Conditioning and renormalizing each input by its own evidence is generally nonlinear in the law, whereas the usual channel inequality applies to a common Markov kernel.

The distinction can be made exact. For $P=P_u$ in the notation of Section~3,
\[
D(P\Vert Q)=\mathbb E_P u-\psi_Q(u).
\]

One can hold $u$ fixed while moving $Q$. If $u$ is nonconstant, concentrating $Q$ near one site drives the divergence to zero, whereas a positive $Q$ gives a positive divergence. Thus a fixed nonzero compositional displacement has no positive lower KL bound uniform over starting points.

\subsection{5.2 A local comparison of two geometries}

Erb and Ay \cite{EA} compare the compositional and information geometries, including the effect of combining cells. Here we compare their local quadratic forms. Section~6.1 derives the KL loss under aggregation directly.

For finite $u$ write $Q_t=\mathcal C(Q e^{tu})$ and $\psi(t)=\log\sum_iQ_i e^{tu_i}$. Then $\psi'=\mathbb E_{Q_t}u$ and $\psi''=\operatorname{Var}_{Q_t}u$. Differentiating $t\psi'(t)-\psi(t)$ gives
\[
D(Q_t\Vert Q)=\int_0^t s\operatorname{Var}_{Q_s}u\,ds
=\tfrac12t^2\operatorname{Var}_Q u+O(t^3).
\]

In the Euclidean norm of centered log coordinates the squared displacement is exactly ${t^2\sum_i(u_i-\bar u)^2}$. At the uniform reference the quadratic forms agree up to a fixed factor. Away from it the KL quadratic form weights sites differently. This identifies the precise local reason that a translation in one geometry can have a varying cost in the other.

\section{6. Which baseline produces which information quantity?}

Use $D(P\Vert Q)=\sum_iP_i\log(P_i/Q_i)$ as in \cite{KL}. For an event of probability $p>0$, its surprisal $-\log p$ compares its probability with certainty. For an event $E$ of positive $Q$-mass one also has the exact distributional formula
\[
D(Q(\cdot\mid E)\Vert Q)=-\log Q(E).
\]

The derivative of the conditional law is $1_E/Q(E)$, constant on its support. This identity needs only one-way absolute continuity.

\begingroup\small\setlength{\LTpre}{4pt}\setlength{\LTpost}{4pt}
\begin{longtable}{@{}P{\dimexpr 0.29\linewidth-4.64pt\relax}P{\dimexpr 0.26\linewidth-4.16pt\relax}P{\dimexpr 0.45\linewidth-7.2pt\relax}@{}}
\toprule
\textbf{\color{ink}Target} & \textbf{\color{ink}Reference} & \textbf{\color{ink}Relative entropy}\\ \midrule\endhead
$P$ on $n$ sites & Uniform $U$ & $\log n-H(P)$\\[2pt]
Joint law $P_{XY}$ & Product $P_XP_Y$ & $I(X;Y)$\\[2pt]
Posterior $P_{X\mid Y=y}$ & Prior $P_X$ & Realized Bayesian information gain\\[2pt]
Joint law $P_{XY}$ & $Q_X Q_{Y\mid X}$ & Marginal divergence plus conditional divergence averaged under $P_X$\\[2pt]
\bottomrule\end{longtable}\endgroup

The first row uses $H(P)=-\sum_iP_i\log P_i$ \cite{Sh}. The second follows by expanding the log ratio, and averaging the third under $P_Y$ gives the second. The uniform formula depends on a finite alphabet. On a continuous space a reference measure has to be chosen and a uniform probability on the whole real line is unavailable.

\subsection{6.1 A loss identity}

Let $C$ denote the cell of a finite partition. Factoring probabilities into cell mass and conditional mass gives
\[
D(P\Vert Q)=D(P_C\Vert Q_C)+
\sum_c P_C(c)D(P(\cdot\mid c)\Vert Q(\cdot\mid c)).
\]

For positive vectors, equality of the full and coarsened divergences is equivalent to constancy of $P_i/Q_i$ within each cell. This connects the statistical sufficiency question in \cite{KL} to the exact reconstruction test of Section~3. For a stochastic channel introduce its output as an additional variable. The input and joint divergences agree because the conditional channel is identical. Applying the same identity in the reverse order proves contraction.

\subsection{6.2 Why composition fails for the scalar report}

For three positive laws,
\[
D(P\Vert S)-D(P\Vert Q)-D(Q\Vert S)
=\sum_i(P_i-Q_i)\log(Q_i/S_i).
\]

The right side records the change of averaging law. If $\log(Q/S)$ is an affine combination of statistics whose expectations agree under $P$ and $Q$, it vanishes. This is the source of the Pythagorean equality in the next section. The identity also shows why taking the same expectation throughout would preserve additivity at the cost of losing the standard KL interpretation for one of the terms.

\section{7. When does a change of reference identify KL?}

Let $s_i\in\mathbb R^k$ be statistic vectors. Fix a mean $m$ for which the slice
\[
\mathcal P_m=\{P_i>0:\ \sum_iP_i=1,\ \sum_iP_i s_i=m\}
\]
is nonempty. For a feasible anchor $P$ let $Q_\theta=\mathcal C(P_i e^{\langle\theta,s_i\rangle})$. All these references have the same KL projection onto the slice. Indeed $\log(P/Q_\theta)$ is affine in the statistics, so for every feasible $R$,
\[
D(R\Vert Q_\theta)=D(R\Vert P)+D(P\Vert Q_\theta).
\]

The inverse question asks which finite convex generators $f$ with $f(1)=0$ make $P$ a minimizer of $\sum_i Q_{\theta,i} f(R_i/Q_{\theta,i})$ for every anchor and tilt. For the geometry of information projection and the Pythagorean identity see \cite[Section~3]{Cs75}. For an axiomatic approach to inference under linear constraints see \cite{Cs}. Trésor, van de Laar and de Vries \cite{TLD} ask which inference rules give consistent answers under equivalent formulations of a problem, such as a relabeling of its outcomes. Fixing a single slice while varying the references changes the quantifiers.

\subsection{7.1 A classification and its degenerate side}

The finite-alphabet theorem \cite{Anchors} states that the tests force a nonnegative multiple of KL as a divergence exactly when the \textbf{distinct} statistic vectors are affinely dependent. Affine additions $a(z-1)$ to the generator are immaterial. Nondifferentiable generators and tied optima are allowed.

Here is the reason for removing duplicate vectors. Group sites with common statistic into blocks. If the distinct vectors are affinely independent, the moment equations determine each block mass uniquely. Tilting the anchor leaves the conditional distribution within every block unchanged. Jensen's inequality in a block $C$ gives
\[
\sum_{i\in C} Q_{\theta,i} f(R_i/Q_{\theta,i})
\ge Q_\theta(C) f(R(C)/Q_\theta(C)).
\]

The right side is fixed by the constraints and the anchor attains equality simultaneously in every block. All finite convex generators pass. In the dependent case \cite{Anchors} uses a minimal affine dependence and the geometry of level sets of the log normalizer to constrain the generator. A dimension count alone would not give that conclusion.

For sites $0,0,1$ and fixed mean in $(0,1)$, the feasible set has a free direction, yet every generator passes. Replacing the sites by $0,1/2,1$ again leaves one free direction and now identifies KL. What changes is whether that direction redistributes mass between distinct statistic values.

Bec, Le Corre and Garivier \cite[Definition~8 and Theorem~10]{BLG} minimize over the second argument in a family determined by the generator and the statistics. Their moment-matching requirement ranges over every finite space and every reference of full support. Even for a binary statistic this requirement singles out KL up to equivalence among strictly convex $C^2$ generators. The quantifier over spaces matters here. Their binary argument uses four sites, three with the same statistic. In our first-argument experiment the mean fixes both block masses and Jensen's inequality makes the anchor optimal for every convex generator.

\subsection{7.2 How much invariance is being tested?}

With three distinct sites and an interior mean, agreement with the KL projection for every positive reference suffices \cite{Projection}. On that slice a minimizing rule fixing feasible laws and invariant under one fixed nonzero tilt at every positive reference also forces a nonnegative multiple of KL \cite{Tilts}. Iterating the step alone gives a discrete group of shifts. The optimization hypothesis does the additional work.

Vecer \cite[Theorems~1 and 6]{Vec} studies a change of numeraire. Fix $P$ and a positive likelihood ratio $\Gamma$ with $\mathbb E_Q\Gamma=1$ for every feasible $Q$. Each $Q$ becomes $\Gamma Q$. The identity $D(P\Vert\Gamma Q)=D(P\Vert Q)-\mathbb E_P\log\Gamma$ shifts every objective value by the same amount. The condition ${\mathbb E_P|\log\Gamma|<\infty}$ holds automatically on our finite space. Requiring the corresponding minimizer invariance across all elementary finite one-period likelihood-ratio families singles out $D(P\Vert Q)$ up to positive scale among smooth convex $f$-divergences with nonaffine generators. In the three-site test above, the feasible slice stays fixed and the reference varies.

An earlier invariance principle is parallel transitivity \cite[Definition~6(ii) and the corollary to Theorem~3]{Cs}. A projection rule $\Pi(L\mid u)$ selects a point of a constraint set $L$ given an initial law $u$. For parallel constraint sets $L,L'$ it requires $\Pi(L'\mid u)=\Pi(L'\mid\Pi(L\mid u))$. In the probability case the characterization there concerns statistical projection rules for $n\ge5$ across linear constraints. Among the statistical rules covered by that characterization, only KL projection is parallel-transitive. For positive interior KL projections the intermediate law is an exponential tilt of $u$ along the common constraint rows. Thus the intermediate tilt leaves the final projection unchanged. The rule itself supplies this tilt. In the three-site experiment above the target slice is fixed and the tilt is specified independently of the rule.

Starting every test at a feasible anchor is different. On three distinct sites the derivative of the tilted mean with respect to the tilt parameter is the strictly positive tilted variance \cite[Section~1]{Tilts}. Every nonzero tilt therefore moves the anchor off the slice, so the output cannot start another anchored test. The lattice tests of \cite{Tilts} and the restricted-subspace tests in \cite{Anchors} retain this distinction. In particular a finite test of whether \emph{every} generator passes does not by itself establish that \emph{only} KL passes when the answer is negative.

\section{8. From exact identification to inference}

On three sites $(-a,0,b)$ with $a,b>0$ choose $0\le m<b$ after reflection if needed. Set $\lambda=b/(a+b)$, $\rho=1-\lambda$, $d=1-m/b$. A feasible choice has the form
\[
P(t)=(\lambda t,d-t,m/b+\rho t),\qquad
v=P'(t)=(\lambda,-1,\rho),\quad 0<t<d.
\]

A reward $u$ is observed through $K=v\cdot u$. Indeed adding a constant or a multiple of the site vector changes the reward by a constant on the slice. At an interior optimum for a differentiable cost the observable equation is
\[
\sum_i v_i f'(P_i(t)/Q_i)=K.
\]

This equation samples the derivative at three log-ratio locations. The reference controls their positions, and the observed choice helps determine them.

\subsection{8.1 Two ambiguities and an intervention}

Common positive scaling of cost and contrast cannot be detected from rankings. In the symmetric middle-mean design a further ambiguity occurs \cite{Reward}. A total variation penalty can be compensated by a middle-action bonus for ordinary KL choices. Under the nonzero-contrast identification hypotheses of \cite{Reward}, the permitted common scale remains the relevant freedom.

Following \cite[Section~7.3]{Overview}, for sites $(-1,0,1)$, mean zero and $P=(w,1-2w,w)$ the KL objective of scale $\tau>0$ gives
\[
M=\log\frac{w^2Q_0^2}{(1-2w)^2Q_-Q_+}
=\frac{u_- -2u_0+u_+}{\tau}.
\]

Give the middle action a known bonus $B\ne0$ and denote the new reading by $M'$. If the continuation contribution to the contrast stays constant, $M'-M=-2B/\tau$ and ${\tau=-2B/(M'-M)}$. This is the condition used in the continuation lemma of \cite{Control}. It allows nonzero continuation contrasts, for example when downstream values stay unchanged.

A stronger condition has a simple interpretation \cite[Section~12.1]{Choice}. For transition laws $P_i^{\mathrm{next}}$, the continuation contrast vanishes for every bounded value function exactly when $\lambda P_-^{\mathrm{next}}+\rho P_+^{\mathrm{next}}=P_0^{\mathrm{next}}$. Integrating gives sufficiency. Necessity follows by testing indicator functions. When an action returns to the decision state, even constancy can fail \cite[Section~5.2 and Proposition~6]{Control}.

\subsection{8.2 Which errors can be traded for which?}

Put $\Lambda(t)=\log(t/(d-t))$. If $0<c_-\le zf''(z)\le c_+$ and $F(t)=\sum_iQ_i f(P_i(t)/Q_i)$, differentiation gives
\[
c_-\lambda \Lambda'(t)\le F''(t)\le c_+ \Lambda'(t).
\]

Indeed the sum $\sum_i v_i^2/P_i(t)$ is $\lambda/t+1/(d-t)+\rho^2/(m/b+\rho t)$, between $\lambda \Lambda'(t)$ and $\Lambda'(t)$. Integrating to an optimum controls score error by log-odds error. Recovering $f'$ over an interval from many such residuals requires another argument \cite[Theorem~3]{Stability}. See also \cite[equation~(2)]{Stability} and \cite[equation~(3)]{Tail}.

\textbf{Finite and growing designs.} A finite set of observed ratios leaves larger ratios untested \cite[Section~7.4]{Overview}. In the unrestricted convex class, add $\epsilon(z-z_*)_+$ with $\epsilon>0$ and $z_*$ above one and all observed ratios. This leaves observed minima unchanged and cannot improve any competitor.

For a different, normalized class, let $h(x)=f'(e^x)$ be nondecreasing with $h(0)=0$, $h(1)=1$ and a known Lipschitz bound. If the true $h$ is strictly increasing and onto $\mathbb R$, the full choice map identifies both $h$ and the contrast \cite[Theorem~2]{Growing}. On dense growing designs, vanishing maximum log-odds error gives local uniform consistency of approximate score minimizers \cite[Theorem~5]{Growing}. The lower curvature bound above ensures surjectivity by integration. Without surjectivity even all references can fail to distinguish two derivatives \cite[Example~4]{Growing}.

\textbf{Where to sample.} Fix $0<m<b$, $r=m/b$ and a benchmark contrast $\kappa$ for unit KL cost. For $0<t<T\le d$ use references $Q_i\propto P_i(t)\exp(-\theta s_i+\kappa\mathbf1_{\{i=0\}})$, where $0$ labels the middle site. The KL minimizer with contrast $\kappa$ is $P(t)$. The one-sided design takes $\theta>0$, so removing the middle weight $e^\kappa$ and normalizing gives a mean below $m$. The two-sided design takes all real $\theta$.

Here \cite{Sampling} allows twice differentiable generators with $f(1)=0$ and $0\le zf''(z)\le c_+$, with $c_+>0$ and no strictly positive lower bound. For each tested $Q$ select any interior minimizer $\hat t$ of $D_f(P(w)\Vert Q)-Kw$, where $D_f(P\Vert Q)=\sum_i Q_i f(P_i/Q_i)$. For $j\in\{+,\pm\}$, denoting the one-sided and two-sided designs respectively, let $\xi_T^j$ be the supremum of $|\Lambda(\hat t)-\Lambda(t)|$ over design $j$. The optimal stability constant $C_j(T)$ is the least constant such that
\[
\inf_{c\ge0}\max\left\{|K-c\kappa|,\,
\sup_{x\in\mathbb R}|f'(e^x)-f'(1)-cx|\right\}
\le C_j(T)c_+\xi_T^j
\]
for all such generators, contrasts and selections with finite discrepancy. Thus $C_j(T)$ measures how errors in choice constrain both the cost derivative and the reward contrast up to a common scale.

As $T\downarrow0$, the one-sided constant $C_+(T)$ stays bounded if $de^\kappa+r\ge d$ and has order $1/T$ otherwise \cite[Theorem~1]{Sampling}. In the latter regime the two-sided constant $C_\pm(T)$ stays bounded for $a<b$, grows logarithmically for $a=b$, and either stays bounded or grows as a fractional power of $1/T$ for $a>b$ \cite[Theorem~2]{Sampling}.

For comparison, suppose every positive reference has a selected interior optimum whose log odds differ from the KL benchmark by at most $\xi$. Under the same upper curvature bound, \cite[Theorem~3]{Stability} gives a single $c\in[0,c_+]$ such that, with $\eta=c_+\xi$,
\[
|K-c\kappa|\le3\eta,\qquad
\sup_{x\in\mathbb R}|f'(e^x)-f'(1)-cx|\le6\eta/\lambda.
\]

This full-reference estimate does not quantify the effect of restricting the sampling interval.

\textbf{Uniformity in the tail.} For each anchor $P(t)$ let $g_t(u)$ be the fitted log odds $\Lambda(\hat t)$ of the exact divergence minimizer $P(\hat t)$ with reference $\mathcal C(P_i(t)e^{u s_i})$ and no reward. For $f\in C^2(0,\infty)$ with $f(1)=0$ and $0<c_-\le zf''(z)\le c_+$, \cite[Theorem~3]{Tail} characterizes the condition
\[
\Omega(U)=\sup_{0<t<d}\ \sup_{\theta,\theta'\in[U,U+1]}
|g_t(-\theta)-g_t(-\theta')|\longrightarrow0
\qquad(U\to\infty).
\]

It holds exactly when there is a single $c\in[c_-,c_+]$ such that $f(z)-cz\log z$ is affine on $[d,\infty)$ and $\exp(f')$ is regularly varying at zero with index $c$. The latter means $\exp(f'(qz)-f'(z))\to q^c$ as $z\downarrow0$ for every $q>0$.

Why take the supremum over anchors? The following example illustrates the distinction discussed in \cite[Sections~10.1 and 10.6]{Choice}. On $(-1,0,1)$ with $m=0$ choose a nonzero smooth bump $\eta$ supported in $(1,2)$ with $\|\eta'\|_\infty\le1/2$. Set $f(1)=0$ and $f'(e^x)=x+\eta(x)$. Then $1/2\le zf''(z)\le3/2$. Fix a feasible positive anchor $P$ and put $Q=\mathcal C(P_i e^{-\theta s_i})$. As $\theta\to\infty$, $\log(P_-/Q_-)\to\log P_-<0$, while the other two log ratios tend to $+\infty$. Eventually all three miss the bump. At $P$ the score is then the KL score, zero because the log ratios are affine in the sites. Strict convexity makes $P$ the unique minimizer. Thus each fixed orbit has eventually constant fitted log odds, although the generator fails the required affine identity on $[1,\infty)$. Compare \cite[Proposition~4]{Tail}.

\section{9. Recovering a forecast family from cuts}

So far the laws were vectors on a fixed alphabet. A forecast on the line can instead be queried at thresholds. A cut at $x$ reports $F(x)$. If $F$ is known up to location $\alpha$ and scale $\beta>0$, two exact cuts $p_j=F_0((x_j-\alpha)/\beta)$ with $x_1<x_2$ yield
\[
\beta=\frac{x_2-x_1}{F_0^{-1}(p_2)-F_0^{-1}(p_1)},\qquad
\alpha=x_1-\beta F_0^{-1}(p_1).
\]

This calculation assumes the standardized shape. The converse in \cite{Finite} starts with a connected family of continuous strictly increasing distribution functions, invariant under positive affine transformations. If two cuts locally identify laws in the sense specified there, the family is one location-scale orbit.

\subsection{9.1 A common signal is a stronger demand}

For a signal $Z$, exact preservation of a prior forecast requires $\mathbb E F_Z(x)=F(x)$ for every threshold $x$ with the same signal. In the Gaussian and full-line Pearson IV and VII location-scale families, a finitely supported signal satisfying all these first-level equalities must leave the state unchanged almost surely \cite[Proposition~5]{Finite}. For Cauchy laws see also \cite[Proposition~5.1]{Bayes}.

The finite test in \cite[Theorem~3]{Finite} concerns \textbf{infinitesimal consistency}. At state $z$ use random displacements $\delta_j$ with $\|\delta_j\|\le r_j\downarrow0$ and $h_j=\mathbb E\|\delta_j\|^2>0$. Each queried probability $g$ must satisfy
\[
\mathbb E g(z+\delta_j)-g(z)=o(h_j).
\]

On the smooth orbits considered there, fix two distinct first-level cuts and test every list containing these anchors and at most three additional queries. Each list may use its own sequence. If all pass, one sequence with at most three outcomes per step works for every query in the class, with the stated asymptotic error. A smooth perturbation of the Cauchy density shows why lists of four first-level queries can fail to suffice.

For a single forecast the regularity and local-update conditions of \cite{Bayes} select Gaussian and full-line Pearson IV or VII laws up to the stated affine freedom. For simultaneous updates the additional non-affine real boundary condition on the parameter comparison selects Cauchy laws. Thus the word “common” carries different demands in Sections~4 and 9. There we applied a prescribed likelihood to two priors. Here a signal must realize two constrained families of forecasts.

\subsection{9.2 Reporting relative to a threshold}

For a Cauchy law with parameter $\alpha+i\beta$ the $\gamma$-quantile is $\alpha+\beta\tan(\pi(\gamma-1/2))$. A change of reference quantile moves the cut predictably. The reporting experiment of \cite{Cuts} compares two consecutive forecasts and records a strict crossing in a prescribed direction. Changing the cut gives a conformal equivalence preserving the filled apex and the real boundary labels. Thus the phase law induced by harmonic measure at the apex is independent of the cut \cite[Theorem~2.1]{Cuts}. Boundedness enters a separate uniqueness result for continuation with prescribed continuous boundary data \cite[Corollary~3.2]{Cuts}.

This is a statement about the distribution of a report, not pathwise equality of the reported states. Two different thresholds can be crossed at different times. The distinction becomes important when sample costs are included.

\section{10. Distribution preservation and observation cost}

A Markov kernel $\mathsf K$ preserves a family $\mathcal F$ when each $P\mathsf K$ lies in $\mathcal F$. The output parameter may change. Preserving a family, fixing every member, and preserving a divergence between every pair are different tests.

In the upper half-plane parametrization of \cite{McC}, the Cauchy density is
\[
p_z(x)=\frac{\operatorname{Im}z}{\pi|x-z|^2},\qquad \operatorname{Im}z>0.
\]

Knight \cite{Knight} characterizes the Cauchy type by invariance of distributional type (reflections allowed) under all real fractional linear transformations with nonzero determinant. Letac \cite{Let} classifies the deterministic maps that preserve a given family, the Cauchy laws.

The principal logarithm has boundary values $\log x$ for $x>0$ and $\log|x|+i\pi$ for $x<0$ when approached from above. The logarithm has nonreal boundary values on a set of positive measure, so its parameter map calls for randomization. Take $\mathsf K(x,\cdot)=\delta_{\log x}$ for $x>0$ and the Cauchy law with location $\log|x|$ and scale $\pi$ for $x<0$. At zero choose any probability law. For a bounded continuous test function, compose its Poisson extension with the logarithm and use the boundary representation of bounded harmonic functions. The resulting expectation is the Poisson extension evaluated at $\operatorname{Log}z$. Thus $p_z\mathsf K=p_{\operatorname{Log}z}$. The classifications in \cite{Bayes} address necessity as well.

The size of the parameter test set matters. Under the hypotheses of \cite{Pearson}, the output shape in the Pearson problem is constant on tests of Hausdorff dimension greater than one, while variations of skewness can occur along the centered scale curve. The stability problem in \cite{Near} instead assumes approximate preservation on a set of prescribed positive area. It propagates a power bound over a compact parameter rectangle in Kolmogorov and total variation distances. Its conclusions include approximation by a single exactly preserving channel under the paper's hypotheses.

\Needspace{12\baselineskip}
\subsection{10.1 A budget of samples}

Three questions illustrate why an experiment must specify its stopping convention.

\begingroup\small\setlength{\LTpre}{4pt}\setlength{\LTpost}{4pt}
\begin{longtable}{@{}P{\dimexpr 0.29\linewidth-4.64pt\relax}P{\dimexpr 0.54\linewidth-8.64pt\relax}P{\dimexpr 0.17\linewidth-2.72pt\relax}@{}}
\toprule
\textbf{\color{ink}Observation budget} & \textbf{\color{ink}Performance criterion} & \textbf{\color{ink}Source}\\ \midrule\endhead
Exactly $n$ Cauchy observations & Minimize over randomized rules the worst-case total variation distance over parameters between the observation-averaged output law and the target exit law & \cite{Approx}\\[2pt]
Random sample count, exact output & Tail decay and moments of the stopping time & \cite{Exact}\\[2pt]
Bernoulli input, fixed budget or stopping & Separation of approximation error from stopping tails & \cite{Coin}\\[2pt]
\bottomrule\end{longtable}\endgroup

Truncating an exact sampler at $n$ and reporting a default on the unfinished event gives an error at most the probability of that event by coupling. The reverse comparison need not hold. The rational Bernoulli example in \cite{Coin} separates the optimal rates. The fixed-shape small-patch estimates of \cite{Approx,Exact} give exponential rates for fixed-budget error and for the tail of the exact stopping time, respectively. Both rates are of order $\delta^2$ in their respective settings near the branch point. Equality of orders in that regime does not imply equality of optimal procedures. Averaging conditional total variation errors would give a different loss, with a lower bound of order $n^{-1/2}$ on a fixed interior ball \cite{Approx}.

\section{11. Two ways to recover geometry from entropy}

\subsection{11.1 An Abel coordinate as a distribution function}

Fix $b>e^{1/e}$ and let $A,S$ be real analytic on the real line, strictly increasing with positive derivatives, normalized at one to zero and satisfying $A(b^x)=A(x)+1$ and likewise for $S$. Then $A(0)=S(0)=-1$. On $[0,1]$, $1+A$ and $1+S$ are distribution functions of laws $\mu_A,\mu_S$ with densities $A',S'$. The Kneser normalization and the forecast construction are discussed in \cite{Bayes,Abel,Rigidity}.

The difference $A-S$ is invariant under an exponential step. Every real argument reaches $[0,1]$ by finitely many permitted forward or backward steps. Negative arguments move there in one step. From above one, repeated logarithms decrease until entry because $b^x>x$ and there is no real fixed point. Therefore
\[
\|A-S\|_{\infty,\mathbb R}
=\sup_{0\le x\le1}|\mu_A[0,x]-\mu_S[0,x]|
\le \operatorname{TV}(\mu_A,\mu_S).
\]

Fix the calibration coordinate $A$ and vary the candidate $S$. Following \cite{Phase}, put $\mathcal L(S)=D(\mu_A\Vert\mu_S)$. The calibration law supplies the averaging measure. The candidate supplies the denominator, the reference position in Section~1. For an event with probabilities $p,q$, Section~6 bounds this divergence below by the binary quantity
\[
d(p,q)=p\log(p/q)+(1-p)\log((1-p)/(1-q)).
\]

The second derivative in $p$ is $1/[p(1-p)]\ge4$ and the minimum occurs at $p=q$. Hence ${d(p,q)\ge2(p-q)^2}$. Taking the supremum gives the convenient estimate $\|A-S\|_\infty\le\sqrt{D(\mu_A\Vert\mu_S)/2}$.

The sharp result \cite{Phase} uses the full binary envelope, in the line of \cite{Vaj}. It proves sharpness within analytic coordinates for uniform displacement, oscillation and total variation.

To see the extra information needed for a metric, consider the potential $\Phi_S(p)=\sum_i\int_1^{p_i}S(x)\,dx$. Its Hessian on tangent vectors is $g_S(p)[v,v]=\sum_i S'(p_i)v_i^2$. Thus the metric uses the densities, one derivative beyond the distribution functions. Write $S=\phi\circ A$ with $\phi(u+1)=\phi(u)+1$. Then $w=\phi'$ is periodic and $S'(x)/A'(x)=w(A(x))$. For $v\ne0$, the ratio $g_S(p)[v,v]/g_A(p)[v,v]$ is a weighted average of these values.

This metric ratio can diverge as $\mathcal L(S)\to0$. A common modulus of continuity for $w$ restores uniform convergence of the ratio to one \cite[Section~4]{Phase}. For an $\ell_0$-Lipschitz ratio $w$, that section gives $\|w-1\|_\infty\le(16\ell_0\mathcal L(S))^{1/3}$ when $\ell_0\mathcal L(S)\le1/16$.

For each fixed Lipschitz bound $\ell_0>0$, \cite[Theorems~3.1 and 4.1, Proposition~8.1]{Uniform} determines the exact supremum of the absolute relative metric error at every attainable loss. The paper denotes $\ell_0$ and $\mathcal L(S)$ by $K$ and $\delta$, respectively. If we know only that $\ell_0\mathcal L(S)\le s$ for some $s>0$, \cite[Theorem~5.1]{Uniform} shows that the bound
\[
\left|\frac{g_S(p)[v,v]}{g_A(p)[v,v]}-1\right|
\le\|w-1\|_\infty\le\big(C(s)\ell_0\mathcal L(S)\big)^{1/3},\qquad C(s)=r_s^3/s
\]
holds uniformly over $\ell_0>0$ with the optimal coefficient $C(s)$. Here $r_s$ is the unique positive solution of $r_s^2+2r_s-2(1+r_s)\log(1+r_s)=s$. At the same threshold $s=1/16$ as in \cite[Section~4]{Phase}, the optimal coefficient is $C(1/16)=3.891157847\ldots$, compared with $16$. At the larger threshold $s=1/6$ it is $4.25308750005\ldots$. As $s\downarrow0$, $C(s)$ tends to $3$ \cite[Corollary~5.2]{Uniform}.

For fixed $\ell_0>0$, the supremum of the absolute relative metric error is asymptotic to $(3\ell_0\mathcal L(S))^{1/3}$ as $\mathcal L(S)\downarrow0$. When $0<\ell_0\le3$, the supremum is strictly below this expression at every attainable positive loss. When $\ell_0>3$, it exceeds the expression at every sufficiently small positive loss \cite[Proposition~6.1]{Uniform}.

Suppose instead that $w$ extends holomorphically to $|\operatorname{Im}z|<\sigma$ with $|w|\le B$ for fixed $\sigma>0$ and $B>1$. As $\mathcal L(S)\downarrow0$, the supremum is asymptotic to $\sqrt{\mathcal L(S)\log(1/\mathcal L(S))/(\pi\sigma)}$ \cite[Theorem~7.1 and Proposition~8.1]{Uniform}. A Lipschitz bound permits a much narrower peak at a given height.

The Bregman divergence $D_{\Phi_S}(p,q)=\Phi_S(p)-\Phi_S(q)-\nabla\Phi_S(q)\cdot(p-q)$ admits a different estimate. For $p\ne q$, \cite[Proposition~4]{Phase} gives
\[
\frac{|D_{\Phi_S}(p,q)-D_{\Phi_A}(p,q)|}{\|p-q\|_1}
\le\sqrt{\mathcal L(S)/2}.
\]

This quantity goes to zero even when the metric ratio diverges. For the sharp improvement obtained by fixing the calibration coordinate see \cite[Section~6]{Phase}.

For the Kneser coordinate at base $e$, residual estimates for trial fields \cite{Bounds} provide a separate route to errors in harmonic measure. The floating-point examples there carry no interval certificates.

\subsection{11.2 Recovering infinitesimal operations from probes}

In \cite{Probes} take positive analytic density functions $\rho_j$ on a connected open domain and a nonempty connected open window $W$ with compact closure inside it. Scale each function to have integral below one on $W$. Only its local values and the residual mass are needed. A local diffeomorphism $\Psi$ near the identity produces
\[
p_j^{\Psi}(x)=\rho_j(\Psi^{-1}x)|\det D\Psi^{-1}(x)|\quad(x\in W),\qquad
p_j^{\Psi}(\partial)=1-\int_W p_j^{\Psi}.
\]

The extra outcome pools all unobserved mass. The scalar report is $\mathcal J(\Psi)=\sum_j D(p_j^{\Psi}\Vert p_j^{\mathrm{id}})$. For comparison of two maps use $\Psi=T_2^{-1}\circ T_1$. A common left composition cancels. Retaining a uniform channel label gives the same contrast up to scale. Pooling densities first would be a different experiment.

For a path with velocity $X$, put $a_j=-\operatorname{div}(\rho_j X)$ and $b_j=-\int_W a_j$. Differentiating twice at the identity gives
\[
G(X,X)=\sum_j\left[\int_W\frac{a_j^2}{\rho_j}
+\frac{b_j^2}{p_j^{\mathrm{id}}(\partial)}\right].
\]

Normalization cancels the first-order terms and the terms linear in second derivatives of the probabilities. If $G(X,X)=0$, then $a_j/\rho_j=0$ on $W$. Subtracting the equation for channel zero gives $X\cdot\nabla\log(\rho_j/\rho_0)=0$ there. Suppose these gradients span $\mathbb R^d$ at one point of $W$. A nonzero analytic minor stays nonzero on a dense open subset of $W$, so continuity forces $X=0$ throughout $W$. This proves separation even for smooth fields extending across $\overline W$. If $X$ is analytic on the connected ambient domain, vanishing extends to that domain. The converse for analytic fields and the minimum of $d+1$ channels follow from \cite[Theorem~1.1]{Probes}. A constant background and densities proportional to $e^{x_i}$ realize this minimum.

Botvinick-Greenhouse and Yang \cite[Theorem~3.1]{Transport} prove generic identification of both diffeomorphisms and vector fields on a compact manifold from $m>2d+1$ positive densities and their respective observations. Their vector-field proof uses the same subtraction of weighted divergences divided by densities. In \cite{Probes} the observer receives a single summed scalar contrast on a local window. Analyticity makes one point of full rank sufficient. The minimum $d+1$ concerns infinitesimal separation and gives no global uniqueness threshold for finite transformations.

Using the commutator construction for flows \cite{Flows} with independently varied parameters, mixed coefficients recover inner products of Lie words \cite{Probes}. A Gram matrix reveals all linear relations since the squared norm of a combination is its coefficient vector applied on both sides of the matrix. For two analytic fields on an interval the five words $X,Y,[X,Y],[X,[X,Y]],[Y,[X,Y]]$ suffice for the finite-dimensionality test. Lyakhov \cite{Ly} gives the length-three criterion for polynomial fields in one variable with rational coefficients. The dimension bound uses the vanishing-order argument of Draisma \cite[Example~1.3]{Dr}. The formal power series version \cite[Lemma~2]{Ly} applies via Taylor expansion at an interior point. Section~5 of \cite{Probes} applies this criterion to analytic fields and shows how to decide it from scalar entropy coefficients through total order six. Sharpness is proved for specified families of designs. A universal lower bound over all separating designs remains a separate problem.

These observations use the Hessian of a contrast. Any smooth stationary contrast with the same normalized Hessian gives the same Gram data. Recovering a Lie algebra from these observations therefore does not identify the full divergence. The inverse experiments of Section~7 extract different information.

\section{12. Synthesis and further experiments}

Three kinds of completeness have appeared. A normalized ratio distinguishes common-update orbits of positive pairs. A sufficient partition retains the pointwise ratio for one binary statistical experiment. A separating system of probes detects tangent directions of transformations. None of these assertions by itself implies either of the others.

A useful design question is how to combine a restriction on permitted evidence with a restriction on observable cells. For a finite partition, a tilt constant on each cell commutes with coarsening. Conversely, if the reported posterior is to depend only on the prior cell masses for all positive priors and there are at least two cells, the likelihood must be constant within each cell. Hold the other cells fixed and move mass between two sites of one cell. Its unnormalized posterior changes in proportion to the difference of the likelihoods there. The fixed positive mass in the other cells makes normalization strictly sensitive to that change. This gives a simple exact boundary for evidence that can be applied after aggregation.

We close with three questions for further study.

\begin{enumerate}
\item For a restricted family of priors, what replaces cellwise constancy in the preceding test, and how can deviations be bounded from posterior errors?
\item For the phase density ratio of Section~11.1, the finite-loss bound in \cite[equation~(7.2)]{Uniform} depends on the strip bound $B$, while the sharp leading term in \cite[Theorem~7.1]{Uniform} is independent of it. Following \cite[Section~9]{Uniform}, we ask how the exact supremum of $\|w-1\|_\infty$ depends on $B$ when the strip half-width $\sigma$ and the positive loss $\mathcal L(S)$ are fixed and $B$ ranges over bounds admitting that loss.
\item For a prescribed class of analytic velocities, which probe designs give a positive lower bound on the nonzero Gram eigenvalues after fixing a normalization? Exact rank and rank under sampling noise require different arguments.
\end{enumerate}

The common issue is what the reference permits us to compare twice. A single value may lose a direction. A family of comparisons can recover it when the experiment controls how the reference or the transformation changes.

\section{Appendix~A. A complete calculation with three sites}

Consider the positive simplex on sites $-1,0,1$. Use adjacent log ratios
\[
x(P)=\log(P_0/P_-),\qquad y(P)=\log(P_+/P_0).
\]

The coordinates determine the law by normalizing $(1,e^x,e^{x+y})$. A tilt of parameter $t$ adds $t$ to each coordinate. The sum and difference
\[
a(P)=\tfrac12(x+y),\qquad c(P)=\tfrac12(y-x)
\]
therefore satisfy $a(T_tP)=a(P)+t$ and $c(T_tP)=c(P)$. In particular, two laws lie on the same tilt orbit exactly when their $c$ values agree. Given two such laws the unique elapsed tilt is the difference of their $a$ values. This calculation displays a clock and an orbit label in the same observation.

The mean-zero slice meets each orbit at $a=0$. Its point is
\[
Q_c=\frac{(e^c,1,e^c)}{1+2e^c}.
\]

The KL projection removes $a$ and retains $c$. In the notation of Section~8 the observable $M$ for a mean-zero choice $P$ and reference $Q$ is $2(c(P)-c(Q))$. A known reward contrast translates the preserved coordinate. Thus the quotient by tilts supplies an explicit coordinate for the choice experiment.

\subsection{A.1 A numerical experiment in exact form}

Take $Q=(1,2,8)/11$. Its adjacent ratios are two and four, so $a(Q)=\frac12\log8$ and $c(Q)=\frac12\log2$. Tilting by $-\frac12\log8$ gives
\[
P=\frac{(\sqrt2,1,\sqrt2)}{1+2\sqrt2}.
\]

Directly, $P_-/P_0=P_+/P_0=\sqrt2$. The invariant $P_-P_+/P_0^2$ is two, equal to $Q_-Q_+/Q_0^2$. The normalization factors cancel. Aggregating the two outer sites into a single cell discards their individual ratio and prevents the observer from checking whether the elapsed tilt was positive or negative. Indeed the normalizer along $T_tP$ is $(1+2\sqrt2\cosh t)/(1+2\sqrt2)$, an even function of time.

\subsection{A.2 Which part of a generator does a score see?}

We restate the interpolation criterion of \cite[Proposition~11.1]{Choice} to connect the observed ratios with the recovery problem in Section~8.2. For a positive interior observation $P^{(j)}$ from reference $Q^{(j)}$ write $\zeta_{ij}=\log(P_i^{(j)}/Q_i^{(j)})$. List the distinct observed log ratios and zero as $\zeta_1<\cdots<\zeta_N$. Let $k(i,j)$ locate each observation and $\zeta_{k_0}=0$. The unknown values $h_k=f'(e^{\zeta_k})-f'(1)$ must satisfy
\[
h_{k_0}=0,\qquad
\sum_i v_i h_{k(i,j)}=K,\qquad
c_-(\zeta_{k+1}-\zeta_k)\le h_{k+1}-h_k\le c_+(\zeta_{k+1}-\zeta_k).
\]

For the class in which the log-scale derivative obeys these secant inequalities globally, with $c_->0$, these linear constraints also suffice. Interpolate the values linearly between knots, extend with permitted outer slopes, and put $f(z)=\int_1^z h(\log u)\,du$. This gives a continuously differentiable strictly convex generator on the positive axis. The integrand grows at most logarithmically at zero. The score conditions give unique minima at the observed points for reward $(0,-K,0)$. This interpolation asserts no twice differentiability at knots. It is a finite-data illustration of the distinction between shape constraints and function recovery in \cite{Stability,Growing}.

\subsection{A.3 Why the quotient calculation does not characterize the cost}

The tilt orbits and $c$ exist before any optimization problem is specified. The map $Q\mapsto Q_{c(Q)}$ is forced by two rules, constancy on each orbit and fixing feasible laws. The extra restriction is that one common generator must rationalize the rule across a sufficiently rich family of references. In the orientation $m\ge0$, even a countable dense subset of the positive references with mean below $m$ suffices \cite[Theorem~1 and Corollary~3]{Projection}. A finite set of tests leaves the freedom described in Section~8.2.

\section{Appendix~B. What a known collection of scalar reports can recover}

A single scalar divergence is generally many-to-one. Varying the reference can remove this ambiguity even if the observer gets only exact values. Here is a finite calculation independent of the differential experiment in Section~11.

Let $Q^0,\ldots,Q^m$ be fixed positive laws and suppose the target $P$ remains unchanged. Set $d_j=D(P\Vert Q^j)$. The terms containing $P_i\log P_i$ cancel in the differences, giving
\[
d_0-d_j=\sum_i P_i\log(Q_i^j/Q_i^0).
\]

Thus the $m$ differences and normalization form a linear system in the target. If the vectors $\mathbf1$ and $\log(Q^j/Q^0)$ span $\mathbb R^n$, it has a unique solution. Conversely if they fail to span, the differences alone cannot identify every positive target. Perturb an interior target slightly in either direction along a nonzero vector orthogonal to their span. This converse deliberately concerns the differences. Retaining $d_0$ gives one additional nonlinear constraint.

If the span has dimension $n-1$, the linear constraints restrict positive candidates to a line segment. Strict convexity of $D(\cdot\Vert Q^0)$ along this segment leaves at most two points with the given $d_0$. Two can occur. For $Q^0=U$ and $Q^1=\mathcal C(e,1,1)$, the laws $(0.3,0.2,0.5)$ and $(0.3,0.5,0.2)$ give identical readings because both references are invariant under exchanging the last two sites.

A transparent design uses $Q^0=U$ and $Q^j=\mathcal C(\exp(\tau e_j))$ for $1\le j<n$, $\tau\ne0$, where $e_j$ is a standard basis vector. Then
\[
P_j=\frac{d_0-d_j+\log((e^\tau+n-1)/n)}{\tau}.
\]

The last probability is the remainder. If every report has absolute error at most $\epsilon$, each of the first $n-1$ coordinates has error at most $2\epsilon/|\tau|$. The last has error at most $2(n-1)\epsilon/|\tau|$. Large $|\tau|$ can make some reference masses very small, so this estimate presupposes an absolute error model for the divergence reports themselves. It is not a sample complexity bound.

Compare this with Section~11. There the target is a local transformation, the law changes with the input density, and the instrument sums the channel divergences before reporting. Subtracting separate channel readings is unavailable. The experiments use log ratios for different reasons, and their required counts cannot be exchanged.

\section{Guide to the results used}

The table lists the assumptions most relevant to each comparison. Sections~4, 6 and Appendix~B give direct calculations. For the cited classification and stability results, the sources specify the full admissible classes.

\begingroup\small\setlength{\LTpre}{8pt}\setlength{\LTpost}{4pt}\renewcommand{\arraystretch}{1.06}
\begin{longtable}{@{}P{\dimexpr 0.1\linewidth-2.4pt\relax}P{\dimexpr 0.19\linewidth-4.56pt\relax}P{\dimexpr 0.35\linewidth-8.4pt\relax}P{\dimexpr 0.36\linewidth-8.64pt\relax}@{}}
\toprule
\textbf{\color{ink}Section} & \textbf{\color{ink}Source} & \textbf{\color{ink}Experimental assumptions} & \textbf{\color{ink}Conclusion used}\\ \midrule\endhead
7.1 & \cite{Anchors} & Fixed feasible mean, all positive anchors and all exponential tilts, common convex generator & Affine dependence of distinct statistic vectors characterizes KL identification\\\addlinespace[3pt]
7.2 & \cite{Projection}, \cite{Tilts} & Three distinct sites, interior mean, common cost, projection agreement or global step invariance with feasible laws fixed & KL up to nonnegative scale\\\addlinespace[3pt]
8.1 & \cite{Reward}, \cite{Control} & Symmetric design, known nonzero bonus, unchanged continuation contrast & The change in log odds identifies scale\\\addlinespace[3pt]
8.2 & \cite[Theorem~3]{Stability} & Upper slope bound for the log-scale derivative, selected interior optima with uniformly controlled log odds at all positive references & Recovery of the cost derivative and contrast up to scale\\\addlinespace[3pt]
8.2 & \cite{Growing} & Dense design, normalized Lipschitz derivatives, strictly increasing surjective truth, vanishing maximum log-odds error & Local uniform consistency\\\addlinespace[3pt]
8.2 & \cite{Sampling} & Positive interior mean, one-sided or two-sided reward-adjusted tests near an endpoint & Bounded, logarithmic or power growth of the stability constants\\\addlinespace[3pt]
8.2 & \cite{Tail} & Exact projection, two curvature bounds, uniform oscillation test over anchors & Half-line agreement and regular variation with matching scale\\\addlinespace[3pt]
9 & \cite{Finite}, \cite{Bayes} & Local identification by two cuts on a connected affine-invariant family, then additional signal consistency tests & Location-scale structure, with further restrictions from updates\\\addlinespace[3pt]
9.2 & \cite[Theorem~2.1]{Cuts} & Directed strict crossings, conformal change of cut preserving apex and labels & Invariance of the phase law\\\addlinespace[3pt]
9.2 & \cite[Corollary~3.2]{Cuts} & Circle test, bounded continuation and continuous compatible boundary values & Uniqueness of continuation\\\addlinespace[3pt]
10 & \cite{Pearson}, \cite{Near} & Exact shape tests above dimension one or approximate Cauchy tests of prescribed positive area & Shape rigidity or quantitative propagation, respectively\\\addlinespace[3pt]
10.1 & \cite{Approx}, \cite{Exact} & Fixed-shape shrinking patches, fixed budget or exact stopped sampling & Comparable orders of exponential rates\\\addlinespace[3pt]
10.1 & \cite{Coin} & Rational Bernoulli factory with fixed or random sample count & Optimal approximation and stopping rates can differ\\\addlinespace[3pt]
11.1 & \cite{Abel}, \cite{Rigidity} & Exponential base above the real fixed-point threshold, Kneser normalization & Background on the Abel coordinate and its construction\\\addlinespace[3pt]
11.1 & \cite{Bounds} & Base $e$, trial fields on the welded strip & Residual bounds for harmonic measure\\\addlinespace[3pt]
11.1 & \cite{Phase} & Normalized analytic Abel coordinates, additional regularity for metric control & Sharp displacement bounds and conditional metric estimates\\\addlinespace[3pt]
11.1 & \cite{Uniform} & Analytic phase densities with Lipschitz or strip bounds & Exact Lipschitz envelope, optimal uniform coefficient and sharp strip asymptotics\\\addlinespace[3pt]
11.2 & \cite{Probes} & Local window with residual mass, analytic densities and fields, rank attained inside the window & Minimum channel count and recovery of Lie relations\\\addlinespace[3pt]
\bottomrule\end{longtable}\endgroup

\section{AI assistance}

ChatGPT (GPT-6.3 Astra) assisted with planning, drafting and revising the survey, comparing manuscripts, checking examples and reviewing citations. The same model was used throughout the work in Codex, including source inspection, editing and validation of notation, Markdown, LaTeX and PDF output.

Claude Opus 5.6 provided AI review of successive drafts, checked cited results, suggested references and supplied the examples in Section~8.2 and Appendix~B concerning fixed anchors and two indistinguishable targets. It also proposed phase-density estimates and proof ideas subsequently developed in \cite{Uniform} and summarized in Section~11.1.

ChatGPT checked and extended the phase-density arguments, separated the research paper from this survey and revised Section~11.1 to summarize its results.

\Needspace{6\baselineskip}\phantomsection\end{document}